\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Stable compression before training},
pdfsubject={Sharp bit and support bounds for interacting empirical objectives}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}

\newcommand{\B}{\mathbb B}

\newcommand{\row}{\mathrm{row}}
\newcommand{\en}{\mathrm{ent}}
\newcommand{\ud}{\mathrm{d}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cD}{\mathcal D}

\newcommand{\cA}{\mathcal A}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Stable compression before training\par}
\vspace{.48em}
{\large Sharp bit and support bounds for interacting empirical objectives\par}
\vspace{.55em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 2 January 2027}
\end{center}

\begin{abstract}
How much of a data set must survive a decision to discard it before choosing the model? In fixed input dimension $d$, let $m=\log(1/\eps)$. We show that $t$ observations require and suffice to retain order $m\min\{t,m^d\}$ bits for a family of residual attention networks with arbitrary width and depth, bounded weights and bounded total residual time. The rate holds for a single message and, for polynomial $t$ in $1/\eps$, through arbitrary binary merges. A single positive substitute distribution suffices. Its worst-case minimal support has order $\min\{t,m^d\}$ even with unrestricted precision. The upper bound controls the objective, its full parameter differential and all higher derivatives with analytic weights. The fixed-time lower bound uses only one bounded scalar $\tanh$ update and equal-weight data of the prescribed length. If total time grows, a single bias derivative already forces $\Omega(2^L)$ bits and positive support at fixed accuracy for $L$ unit updates and sufficiently many observations. We also derive finite-time optimizer bounds. The proof converts reconstruction error in local moments to a uniform error bound on interacting models, without controlling individual reconstructed points. This bound assumes exact subsequent network evaluation. A finite diagnostic shows why the distinction matters. A positive rule prevents the nonpositive denominators seen in signed decoding. At matched bit budgets, positive reconstruction failed the joint value and derivative test in 75 of 252 cases, versus 121 for signed decoding and 37 for simple quantiles.
\end{abstract}

\section{The order of decisions}

Imagine having to compress a multiset before deciding which neural network will run on it. An analyst may later choose the first projection, the score matrices, the number of interactions and the parameters to train jointly. A replacement distribution has to answer every one of those choices. Changing the distribution changes even the function being integrated. In an attention network the next representation of an observation depends on the other observations, which themselves evolve at every step.

Our first question concerns the number of bits a message must contain, allowing an arbitrary decoder. Our second question concerns the number of points in a single replacement distribution on which all future computations can be carried out. In principle one such point could encode unlimited information in its coordinates. The second question requires running the chosen network on those points with their probability weights, limiting how it can use that information.

The two answers have a simple relation. At small error each useful point costs order $\log(1/\eps)$ bits. The effective number of points grows as a power of this logarithm and never has to exceed the original sample size. A bounded analytic family already forces this much information without any interaction among observations. Allowing interactions and derivatives across all layers does not increase the order under the stated restrictions.

\smallhead{Two sources of instability.}
A reader built by applying a signed Taylor rule to each attention integral can divide by a small or negative approximate normalizer. A positive law eliminates this particular failure. Separately, two positive laws that match a prescribed moment list may still have very different gradients. Our error estimate specifies how local the moments must be to exclude this second failure. Its sufficient scale can be far smaller than a convenient experimental grid.

\section{Setting and results}

Let $d\ge1$ be fixed. Inputs lie in $X=\B_r^d$, the closed unit ball for $1\le r\le\infty$. We write $\mu=t^{-1}\sum_{i=1}^t\delta_{x_i}$, with $t\ge1$ and repetitions allowed. Throughout the paper a positive rule is a probability measure with nonnegative weights. Zero weights do not count towards its support.

\subsection{The family of computations}\label{s:model}

For a finite positive law $\lambda$ and arbitrary finite width $w$, define a field $z_0^\lambda(x)=Ax+b$ in $\R^w$. At step $j$ abbreviate $z=z_j^\lambda$ and suppress subscripts on the dynamic matrices. Set
\begin{align}
 S(x,y)&=z(x)^\T P z(y),\qquad
 Z(x)=\int e^{S(x,y)}\,\ud\lambda(y),\nonumber\\
 V(x)&=\int e^{S(x,y)}D z(y)\,\ud\lambda(y),\qquad
 H(x)=V(x)/Z(x),\label{eq:head}\\
 z_{j+1}^\lambda(x)&=z(x)+h_j\tanh\!\left(Bz(x)+CH(x)+b_j^{\rm step}\right).
 \label{eq:step}
\end{align}
The activation is coordinatewise. The scalar objective after any finite number $L$ of steps, including zero, is
\begin{equation}\label{eq:read}
 J_\lambda(\theta)=\int a^\T z_L^\lambda(x)\,\ud\lambda(x).
\end{equation}
We use a row norm $\nm{M}_{\row,s}=\max_i\nm{M_{i,:}}_s$ and an entry norm $\nm P_{\en}=\sum_{ij}|P_{ij}|$. For fixed $1\le s\le\infty$, $B_*\ge1$ and $0<T<\infty$, impose
\begin{align}
 &\nm A_{\row,s},\ \nm b_\infty,\ \nm a_1\le B_*,
 \qquad h_j\ge0,\quad \sum_j h_j\le T,\label{eq:init}\\
 &\nm B_{\row,1},\ \nm C_{\row,1},\ \nm D_{\row,1},\
 \nm P_{\en},\ \nm{b_j^{\rm step}}_\infty\le B_* . \label{eq:dynamic}
\end{align}
The last line applies at every step. In particular $\nm P_{\en}$ controls a bilinear form on a pair of unit $\ell_\infty$ balls regardless of width.

Let $\nm{\cdot}_*$ be the maximum of all displayed parameter block norms, excluding the fixed step sizes. The ambient $n$th parameter differential is tested against $n$ directions, each of norm at most one, giving its multilinear norm $\nm{\cdot}_{\op}$. Identical perturbations at repeated parameter positions give derivatives for tied parameters. For $0<R\le1$ define
\begin{equation}\label{eq:metric}
 \cD_R(\mu,\nu)=\sup_{\rm models}
 \max\left\{\abs{J_\mu-J_\nu},\
     \sup_{n\ge1}\frac{R^{n-1}}{n!}
     \nm{\ud^n J_\mu-\ud^n J_\nu}_{\op}\right\}.
\end{equation}
The first differential has weight one. For large $n$ the permitted absolute error grows as $n!R^{1-n}$. All the model choices in \eqref{eq:metric} may depend on the message.

\subsection{Sharp costs}

All constants below may depend on $d,r,s,B_*,T$. Logs are natural except in explicit bit counts. We state rates for sufficiently small $\eps$ and write
\[
             m=\log(1/\eps),\qquad K=\min\{t,m^d\}.
\]

\begin{theorem}[Retained information]\label{t:bits}
For a fixed $R>0$ depending only on the given constants, a deterministic message of $O(mK)$ bits determines a positive law $\nu$ on $X$ with $\cD_R(\mu,\nu)\le\eps$. This single-message bound holds for every $t$, counting only information retained at the end of encoding.

For arbitrary binary merges a deterministic construction achieves the same guarantee at every node, using at a node of size $t$
\begin{equation}\label{eq:stream}
  O\!\left(\min\{tm,\ m^d(m+\log(2t))\}\right)
  \quad\text{bits}.
\end{equation}
In particular it achieves $O(mK)$ when $t\le\eps^{-C}$ for any fixed $C$, with a constant also depending on $C$.

Conversely, any message that answers even the value queries to uniform error $\eps$ needs $\Omega(mK)$ bits. The lower bound grants the decoder $t$ and permits arbitrary simultaneous answers, with success probability at least $2/3$ on each data set. It holds for width one and a single step with $C=D=P=0$ in \eqref{eq:head}--\eqref{eq:step}.
\end{theorem}

\begin{theorem}[Positive support]\label{t:nodes}
The smallest worst-case support size of a finitely supported probability law $\nu$ on $X$ with $\cD_R(\mu,\nu)\le\eps$ is $\Theta(K)$. Both messages above admit decoders with this upper bound. The lower bound allows arbitrary real coordinates and weights, and requires only the same value queries as Theorem~\ref{t:bits}. For the support upper bound alone one may even select a weighted subset of the original rows offline.
\end{theorem}

The proofs separate three issues. Section~\ref{s:stab} gives a bound that any positive reconstruction can use. Section~\ref{s:encode} constructs finite messages and a decoder via rational linear programming on a grid. Section~\ref{s:lower} builds many empirical response functions that cannot be confused. The lower proof needs $T>0$. Without a residual step, the family in \eqref{eq:read} observes only linear means and constants.

\smallhead{What training can use.}
For any subset of the allowed models, a solution with surrogate objective within $\gamma$ of its infimum has original objective within $\gamma+2\eps$ of its infimum. This follows by applying the value bound twice. At any chosen parameter, the norm of the original differential differs from that on the surrogate by at most $\eps$. These conclusions apply at adaptively selected parameters. We quantify trajectory error below, conditional on the optimization region. No population risk bound is assumed.

\section{Related work and scope}

\smallhead{A companion result.}
The model and the finite stress designs come from \emph{Storing data before choosing the network} \cite{comp}. That manuscript treats dimension as a growing resource. When $\alpha=1/r+1/s-1>0$ its memory bound for values and first differentials is $O(\eps^{-1/\alpha}\log(2dt/\eps))$ with dimension-independent constants. Its high-dimensional lower bound uses only means. It gives both a compatible empirical law and a direct decoder on arrays of derivatives. Here the constants can grow rapidly with $d$, and $r,s$ are unrestricted. We determine a different regime, including the prescribed-length transition, a lower bound against arbitrary decoders and the minimum positive support. Our proof uses ordinary local moments at every anchor and a joint complex neighborhood of inputs and parameters. The finite comparisons reuse the earlier readers to isolate what can and cannot be repaired at the same moment information.

\smallhead{Statistics for later model choice.}
PASS-GLM \cite{pass} uses polynomial approximate sufficient statistics for generalized linear models. Karnin and Liberty \cite{karnin} obtain discrepancy-based sketches and coresets including results for analytic functions of dot products. Tukan et al.\ \cite{tukan} seek a common coreset for neural networks by radial basis approximation. Gradient matching \cite{zhao,gradmatch}, gradient approximation \cite{craig} and second-order coresets \cite{pool} address training on reduced data. Nearly optimal attention coresets \cite{liberty} address simultaneous queries of a given attention read. Measure-input transformers and their regularity are studied, for example, by Furuya et al.\ \cite{furuya}. We ask for retained bits before fixing any of the interacting maps, including all future steps and derivatives. The laws here describe multisets. Causal attention, positional inputs of unbounded dimension, arbitrary normalization layers and unbounded residual time are outside the statement.

\smallhead{Positive quadrature and stability.}
Finite positive representation of finitely many moments is classical Tchakaloff theory \cite{bayer}. Positive kernel quadrature and recombination appear in Hayakawa et al.\ \cite{hayakawa}. Wu and Yang \cite{wu} project to a feasible moment space and apply Gaussian quadrature. Musco et al.\ \cite{musco} analyze reconstruction in Wasserstein distance from noisy Chebyshev moments. We use standard positive quadrature and a feasibility problem. The relevant accuracy criterion here concerns analytic tests of a recursively evolving law. It need not resolve near-coincident atoms in a moment inversion.

\smallhead{Entropy.}
Logarithmic powers in entropy estimates for analytic functions are classical \cite{kt}. Gao, Li and Wellner \cite{gao} study entropy for Laplace transforms of probability measures. Siegel and Xu \cite{siegel} study approximation and entropy of variation spaces, including classes generated by sigmoids. The size of the parameter domain matters. A dictionary with arbitrarily steep ridges can yield very different rates. Our lower bound needs many separated functions \emph{inside} a restricted family of averages of bounded analytic ridges, with exactly $t$ equal-weight terms. An upper bound for a larger analytic class cannot supply this step.

\section{A stability bound for positive reconstructions}\label{s:stab}

Round each coordinate of $x\in X$ toward zero to a multiple of a dyadic $\eta\in(0,1)$. Denote the resulting anchor by $c=c(x)$ and put $u=(x-c)/\eta$. Thus $c\in X$ and $\nm u_\infty\le1$. Write $\cA$ for the finite anchor set and $S_0=|\cA|$. For a multi-index $\beta\in\mathbb N_0^d$ put
\begin{equation}\label{eq:moment}
  M_{c,\beta}(\lambda)=\int\ind\{c(x)=c\}\, u^\beta\,\ud\lambda(x),
 \quad
 \Delta_k=\max_{c,\ |\beta|\le k}
       \abs{M_{c,\beta}(\mu)-M_{c,\beta}(\nu)}.
\end{equation}
These are masses of moments, without conditioning by the cell probability. We include $\beta=0$.

\begin{proposition}[A test for any positive decoder]\label{p:cert}
There exist $\eta_0,R>0$ and $C_0<\infty$ determined only by the fixed constants such that, for any dyadic $\eta\le\eta_0$, any $k\ge0$ and any two finite positive laws on $X$,
\begin{equation}\label{eq:cert}
       \cD_R(\mu,\nu)\le C_0\left(S_0\Delta_k+4^{-k-1}\right).
\end{equation}
The same estimate holds if atoms on cell boundaries are assigned to one of the incident cells with $\nm{x-c}_\infty\le\eta$.
\end{proposition}

For a numerical reconstruction the right side can use the sum of an encoder tolerance and a measured moment residual against the message. The estimate requires no separation of nodes, no inverse Gram matrix and no comparison of recovered weights one by one. It is a stability statement about the computed law in exact network evaluation. Floating-point error in the forward and backward passes is a separate issue.

\subsection{A uniform complex neighborhood}

In complex variables all matrix transposes in the model remain algebraic transposes. Extend the parameter block norms using complex moduli. Write $Q=[-1,1]^d$. The following lemma uses a real, positive reference law even when varying parameters in the complex domain.

\begin{lemma}\label{l:tube}
There are constants $\rho,\sigma,c_*,M>0$ independent of the width and the number of steps with the following property. For every real allowed model, any complex parameter increment $v$ with $\nm v_*\le\sigma$, and any finite positive law $\lambda$ on $X$, the fields for $\theta+v$ extend holomorphically in the input $x$ and the increment on a neighborhood of
\[
   \left\{x:\inf_{x_0\in Q}\nm{x-x_0}_\infty\le\rho\right\}
   \ \times\ \{v:\nm v_*\le\sigma\}.
\]
All states are bounded in maximum norm by $M$, and all normalizers have modulus at least $c_*$. For each real $x\in Q$ the functions of $y$
\[
  e^{S(x,y)},\quad e^{S(x,y)}D z(y),\quad a^\T z_L^\lambda(y)
\]
are bounded in maximum norm by $M$ on the same input neighborhood, enlarging $M$ if needed. Parameters in these functions include the increment.
\end{lemma}

\begin{proof}
For the real model, $U=B_*(d+1)+T$ bounds the maximum norm of all states on $Q$. Write $W=2+B_*+U$, $C=512 W^5$ and choose
\[
 \rho=\sigma=\frac{\exp(-CT)}{100CW^2}.
\]
Let $e_j$ be the largest complex-to-real state discrepancy at inputs within $\rho$ of one another, comparing the perturbed model to the reference on $Q$. In particular all source rows compare with themselves. Put $a_j=e_j+\sigma$. The row bounds give $a_0\le 8W^2\rho$. While $a_j\le1/(2C)$, expanding the bilinear score and the value gives
\[
 |\Delta S|\le 3W^2a_j\le 1/4,\qquad
 \|\Delta(Dz)\|_\infty\le 2Wa_j.
\]
For each query use the real reference weights $\ud\pi=e^{S_{\rm real}}\ud\lambda/Z_{\rm real}$. The perturbed head equals
\[
 \frac{\int e^{\Delta S}Dz\,\ud\pi}{\int e^{\Delta S}\,\ud\pi}.
\]
The denominator has real part at least $e^{-1/4}\cos(1/4)>1/2$, and
$|e^{\Delta S}-1|\le2|\Delta S|$. Subtract the real head inside the numerator. The change of value contributes at most $8Wa_j$ after division. The change of weights multiplies a centered value of norm at most $2W^2$ and contributes at most $24W^4a_j$. Thus the head discrepancy is at most $40W^4a_j$ and the preactivation discrepancy at most $64W^5a_j$. On $|\operatorname{Im}z|\le\pi/4$ the modulus of $\tanh'$ is at most two. Hence
\[
 a_{j+1}\le(1+Ch_j)a_j,\qquad a_j\le e^{CT}a_0<1/(2C).
\]
The slack gives holomorphy by finite composition. The original normalizer has modulus at least $c_*=\tfrac12e^{-W^3}$ and $M=e^{2W^3}$ suffices for all displayed bounds. In particular the Gibbs normalization keeps the possibly large reciprocal of $c_*$ out of the propagation coefficient. With the largest dyadic $\eta\le\rho/(4d)$ the cell count satisfies
$\log S_0\le d\log(1+16d/\rho)$. This is a sufficient resolution estimate.

\end{proof}

\subsection{From moments to an interacting computation}

\begin{proof}[Proof of Proposition~\ref{p:cert}]
Choose $\eta_0\le \rho/(4d)$. For every scalar component $f$ of a test in Lemma~\ref{l:tube}, the Taylor coefficient of $u^\beta$ in $f(c+\eta u)$ has modulus at most $M(\eta/\rho)^{|\beta|}$ by the polydisc Cauchy estimate. At degree $j$ there are at most $d^j$ coefficients, by assigning a sorted word to each multi-index. Summing the polynomial part against the moment discrepancies and bounding both tails absolutely gives
\begin{equation}\label{eq:test}
 \left|\int f\,\ud(\mu-\nu)\right|
      \le \tfrac43 M\left(S_0\Delta_k+2\cdot4^{-k-1}\right)=:\tau .
\end{equation}
Each tail is integrated against a probability law, so no cell count multiplies the tail.

For a quantitative comparison put $\lambda_s=(1-s)\mu+s\nu$ for $s\in[0,1]$, at a fixed complex parameter choice. Differentiate the recursion in $s$. If $b_j=\sup_{x\in Q}\|\partial_s z_j(x)\|_\infty$, the field contribution to the head derivative is the normalized average of
\[
 D\partial_s z(y)+(Dz(y)-H(x))\partial_s S(x,y).
\]
The absolute weights have total at most $2e^{1/4}<3$ by the real reference argument. The score derivative is bounded by $2W^2 b_j$ and the head norm by $3W^2$. The contribution therefore costs at most $32W^4 b_j$. The measure derivative, holding the fields fixed, costs at most $(1+3W^2)\tau/c_*$ by \eqref{eq:test}. Consequently with the same $C$ as above,
\[
 b_0=0,\qquad b_{j+1}\le(1+Ch_j)b_j+Ch_j\tau/c_*,
 \qquad b_L\le(e^{CT}-1)\tau/c_* .
\]
Differentiate the terminal integral and integrate over $s$. Thus the objective discrepancy is at most $C'\tau$, with $C'=1+W e^{CT}/c_*$. Only the forcing term pays for the unnormalized integrals.

For any $n$ unit directions $\xi_i$ put $v=\sum_{i=1}^n q_i\xi_i$. The polydisc $|q_i|\le\sigma/n$ lies in the permitted ball. The coefficient of $q_1\cdots q_n$ is the mixed $n$th differential in those directions. Cauchy's estimate bounds it by $C'\tau(n/\sigma)^n\le C'\tau n!(e/\sigma)^n$. Take $R=\min(1,\sigma/e)$ and absorb the factor $1/R$ into the constant. This proves \eqref{eq:cert}.
\end{proof}

\subsection{A wider class of scores and gates}
All head estimates above hold with the complex bilinear norm
\[
 \|P\|_{\Box}=\sup_{\|u\|_\infty,\|v\|_\infty\le1}
                         |u^\T P v|,\qquad u,v\in\C^w ,
\]
in both the model and its directions. The entry budget implies this bound. For $P=P_0/w$, Cauchy--Schwarz gives $\|P\|_{\Box}\le\|P_0\|_{2\to2}$, permitting dense full-rank matrices. The other row bounds are retained. The scalar lower bounds are unchanged for the enlarged family.

A spectral bound alone on every local matrix does not justify the coordinatewise strip argument. A row proportional to $(1,\ldots,1)/\sqrt w$ can turn an imaginary input perturbation of size $c/\sqrt w$ per coordinate into an imaginary value $c$. For $c=\pi/2$ this reaches a pole of $\tanh$. Measuring the input by root mean square does not remove this obstruction.

For fixed budgets the upper argument also covers gates holomorphic near each compact real interval with at most linear growth on the real axis. Indeed, if $|\phi(t)|\le C_\phi(1+|t|)$, the real state bound follows by multiplying $1+\|z_j\|_\infty$ at most by $1+C_\phi(1+B_*+B_*^2)h_j$. Use the resulting bounded preactivation interval, a smaller complex neighborhood and the supremum of $|\phi'|$ there in place of two. This covers the exact Gaussian error linear unit and $t/(1+e^{-t})$. Normalizing the argument of the gate by
$\big(\delta^2+w^{-1}\sum_i z_i^2\big)^{1/2}$ for fixed $\delta>0$ also preserves the argument. For imaginary parts of modulus less than $\delta/2$ the radicand has real part at least $3\delta^2/4$. Use the principal branch and differentiate the sum of squares, whose differential is bounded by $2\|z\|_\infty$ in maximum norm. Constants depend on the gates and $\delta$.

\subsection{What the derivative guarantee buys during optimization}
Fix an architecture and a linear Euclidean parameterization with $\|v\|_*\le A_0\|v\|_2$. This conversion can depend on width and tying. On a convex allowed region put $F=J_\mu$, $G=J_\nu$. The metric gives uniform gradient error $\delta_1=A_0\eps$ and Hessian error $\delta_2=2A_0^2\eps/R$. The multivariate Cauchy estimate above gives a Hessian bound $L_H=2M(A_0/R)^2$ and a Hessian Lipschitz constant $L_3=6M(A_0/R)^3$ for $F$. A common smooth regularizer adds its corresponding bounds and cancels from the two errors.

\begin{proposition}[Trajectory comparison]
For equal initial conditions, gradient flow separation at time $s$ is at most $\delta_1(e^{L_Hs}-1)/L_H$ while both stay in the region. For gradient descent with step $a>0$ replace $e^{L_Hs}$ by $(1+aL_H)^j$ after $j$ updates. The discrete bound includes common Euclidean projection onto a closed convex set inside the region. Use the continuous limits when $L_H=0$.
\end{proposition}
\begin{proof}
Add and subtract the true gradient at the second iterate. For distance $D$ the upper right derivative is at most $L_HD+\delta_1$. Nonexpansiveness gives $D_{j+1}\le(1+aL_H)D_j+a\delta_1$. Integration and summation give the two assertions.
\end{proof}
If $F$ has Hessian at least $\mu_0 I$ on a closed ball of radius $r_0$ about its stationary point and $\delta_1<\mu_0 r_0$, both descent fields point inward on its boundary. For $a\le 1/L_H$, the true step contracts by $1-a\mu_0$ by integrating the Hessian on a segment. Adding $a\delta_1$ preserves the ball. Flow and discrete distances starting together inside it are at most $\delta_1/\mu_0$ by the same inequalities with contraction. If $\delta_2<\mu_0$ the second objective is also strongly convex there. At the two minima the spectral discrepancy is at most $\delta_2+L_3\delta_1/\mu_0$ by the variational eigenvalue bound.

Use the same fixed damping matrix at every point for both objectives. For damped Hessians of both objectives bounded below by $\zeta I>0$ and gradients bounded by $G_0$, the two inverse-Hessian directions at one point differ by at most $\delta_1/\zeta+G_0\delta_2/\zeta^2$ by subtracting inverses. The true direction is Lipschitz with constant $L_H/\zeta+G_0L_3/\zeta^2$. Substitution in the discrete recurrence gives a finite-time bound. A separate metric tensor would need its own approximation and inverse bounds.

\section{An encoding and a positive decoder}\label{s:encode}

\begin{proof}[Upper bounds in Theorems~\ref{t:bits} and \ref{t:nodes}]
Fix a dyadic $\eta\le\eta_0$, so that the number $S_0$ of cells is constant for this proof. Choose a nonnegative integer $k=O(m)$ and a dyadic $\delta$ of order $\eps$ such that
\begin{equation}\label{eq:tol}
         C_0(3S_0\delta+4^{-k-1})\le\eps .
\end{equation}
Let $g$ be the largest dyadic at most $\eta\delta/(k+1)$, taking $\delta<1$. Round each incoming coordinate toward zero to a multiple of $g$. This retains membership in $X$ and the original anchor because the grids are nested. The monomial $u^\beta$ changes by at most $|\beta|g/\eta\le\delta$ by telescoping the product of factors of modulus at most one.

\smallhead{One message.}
For $t\le\lfloor m^d\rfloor$ store the snapped observations. They cost $O(tm)$ bits as $\log(1/g)=O(m)$, and their empirical law already satisfies \eqref{eq:tol} with $\Delta_k\le\delta$. For a longer sample compute the moments of the snapped empirical law and round each \emph{average} to accuracy $\delta$. This may use additional temporary precision. There are
\[
                       p=S_0\binom{k+d}{d}=O(m^d)
\]
entries. The final message requires $O(pm)$ bits, independently of the original sample size. It need not keep the count in this case. One flag distinguishes the formats.

\smallhead{Merges.}
Use the same short format until crossing the cutoff $\lfloor m^d\rfloor$. In the long format, instead of rounding an average, round each snapped monomial toward zero to a multiple of $\delta$ before accumulation. Store the integer sums in units of $\delta$ and the count. This costs $O(p(m+\log(2t)))$ bits. At a merge either concatenate two short lists or convert any short lists to the long format and add. Each original contribution is rounded exactly once under every merge order. Dividing by the count gives a table within $\delta$ of the snapped moments. The count of a short list needs $O(\log(2t))$ bits, absorbed by its stated cost. Since $\log(2t)=O(m+\log(t/m^d))$ above the cutoff, the two formats obey \eqref{eq:stream} also for very large $t$.

\smallhead{Positive reconstruction from either long format.}
Given the table $\widehat M$, form a matrix $F$ whose columns are the $p$ features in \eqref{eq:moment} evaluated at the finite lattice $G=X\cap(g\mathbb Z)^d$. Find a vector $w$ satisfying
\begin{equation}\label{eq:lp}
       w\ge0,\qquad \sum_{x\in G}w_x=1,\qquad
               \nm{Fw-\widehat M}_\infty\le\delta .
\end{equation}
The snapped empirical weights witness feasibility, even though they are unknown. Every feasible rule has $\Delta_k\le3\delta$ from the original law, accounting for snapping, recording and decoding in turn. Proposition~\ref{p:cert} and \eqref{eq:tol} finish the error bound.

There exists a feasible rule on at most $p+1$ lattice points. If more columns have positive weights, their augmentations by a final entry one are linearly dependent. Moving the weights along this dependence until a positive entry first vanishes preserves both $Fw$ and the total mass. Repeat. Alternatively take an extreme point of the feasible polytope. This proves the support upper bound for message decoders. For the offline subset statement, perform the same elimination directly on the exact moments of the original rows. Use the full sample whenever that gives a smaller support.
\end{proof}

\smallhead{Computational qualifications.}
The support bound describes the final rule. To see the separate cost of finding it, the lattice lies in a box of at most $(2\lfloor 1/g\rfloor+1)^d$ points, and the dense feature matrix can have $p$ entries for each point. Thus the lattice has $(1/\eps)^{O_d(1)}$ points for fixed constants. Its feature entries are dyadic with $O(k\log(1/g))$ bits. Given the grid and tolerances, \eqref{eq:lp} is a rational linear program of size polynomial in $1/\eps$ and $\log(2t)$. A vertex can be obtained by polynomial-time linear programming, for example by successive optimization of coordinates restricted to the previous optimal face. The face-defining optimal values have polynomial bit lengths by the determinant bound for vertices of the original polytope. Constructing the grid requires a membership test for $X$ on lattice points. This is immediate for $r=1,2,\infty$. For a general exponent we count those membership tests separately. The proof permits exact input rounding and gives no small practical bound on the constants or the workspace for the decoder.

\smallhead{Relation to subset-tagged moments.}
If $S$ records the nonzero coordinate names and values of an anchor, the exact moment conditioned by $\ind\{E\subseteq S\}$ is the sum over full supports containing $E$. Descending by support size and subtracting strict supersets recovers every full-cell moment. Conversely one can sum the cells. Thus for an exact unpruned list the information is the same up to known scaling. The equivalence does not identify separately rounded tables or recover entries discarded by a sparse summary.

\subsection{Positive decoding by local polynomial minimization}
One can avoid enumerating the fine lattice at the cost of a polynomial minimization oracle. Keep the tagged compact domains $X_c=X\cap\overline{\{x:c(x)=c\}}$. Use only actual nonempty cells. Extend the monomials by continuity within each tag. Write $v(x,c)$ for the length-$p$ vector of features, zero outside the block of tag $c$. An oracle call returns a global minimizer and its value. A call minimizing $y^\T v$ consists of one degree-$k$ minimization in $d$ variables per cell followed by a comparison. The only coupling between tags in a positive rule is total mass. One may equivalently optimize the feasible mass interval of each cell and then allocate masses summing to one.

\begin{proposition}
In exact real arithmetic, $O(p^2\log(2p/\delta))$ such calls and a finite linear program suffice to recover a law on at most $p+1$ tagged points within $2\delta$ of the recorded moments in maximum norm. This uses no lattice in the decoder.
\end{proposition}
\begin{proof}
Write $a=v-\widehat M$, so $\|a\|_\infty\le3$. The snapped distribution implies $\min y^\T a\le\delta$ for $\|y\|_1\le1$. Begin with the Euclidean unit ball and test its center, then the center of each enclosing ellipsoid. Outside the unit $\ell_1$ ball make a central cut by the signs of the center. Inside it, store a minimizing atom and retain the side $y^\T a\ge y_{\rm center}^\T a$. Each cut preserves all candidates in the unit $\ell_1$ ball with $y^\T a\ge 3\delta/2$ on the atoms stored so far. If $a=0$ stop immediately.

If no convex combination of stored atoms attains error $2\delta$, strict separation from the closed cube supplies a vector of unit $\ell_1$ norm with minimum scalar product greater than $2\delta$. Multiply it by $7/8$. The ball of Euclidean radius $\delta/(16\sqrt p)$ about this point lies in the retained region by the norm bounds. For $p>1$, in coordinates mapping the old ellipsoid onto the unit ball and the cut to $x_1\ge0$, use center $e_1/(p+1)$, first radius $p/(p+1)$ and remaining radii $p/\sqrt{p^2-1}$. Substitution verifies containment of the half-ball. The volume ratio is at most $\exp[-1/(2(p+1))]$ by $\log(1+x)\le x$. For $p=1$ bisect. After the stated number of cuts the retained ball is impossible. Solve the finite feasibility problem on the stored atoms and eliminate redundant support as before.
\end{proof}
Together with the original snapping and recording errors the discrepancy is at most $4\delta$. Adjust \eqref{eq:tol} accordingly. Boundary tags are allowed by Proposition~\ref{p:cert}. The reduction prices the oracle, without a polynomial bit-time guarantee for exact global minimization or exact algebraic outputs. It does not assume a convergence rate for adding atoms by local descent.

\section{How much a single bounded ridge can distinguish}\label{s:lower}

Take $h=\min(T,1)$, $f(z)=z+h\tanh z$, and
\begin{equation}\label{eq:ridge}
             F_\lambda(u)=\int f(u^\T x)\,\ud\lambda(x),
             \qquad \nm u_s\le1 .
\end{equation}
These are legal queries with width one, $A=u^\T$, $B=a=1$, one step of size $h$, zero biases and zero remaining matrices. We first show that a small uniform response difference forces many accurate moment identities. Then we show those moments can vary in many independent directions even for equal-weight laws.

\begin{lemma}[Odd moments from real queries]\label{l:odd}
There is $c_0>0$ such that for sufficiently small $\eps$, if two probability measures on $X$ satisfy $\sup_{\nm u_s\le1}|F_\mu(u)-F_\nu(u)|\le2\eps$, then
\[
      \left|\int x^\gamma\,\ud(\mu-\nu)\right|\le\eps^{1/3}
      \qquad\text{for all odd }|\gamma|\le c_0 m .
\]
\end{lemma}

\begin{proof}
Write $\tanh z=\sum_{i\ge0}(-1)^i a_i z^{2i+1}$. The differential equation $y'=1-y^2$ gives
\[
   a_0=1,\qquad (2i+1)a_i=\sum_{j=0}^{i-1}a_j a_{i-1-j}\quad(i\ge1).
\]
Induction gives $3^{-i}\le a_i\le1$, since $i/(2i+1)\ge1/3$ for $i\ge1$. In particular the expansion is valid on $|z|<1$ by convergence and the local Taylor identity.

Restrict $u=v/(64d)$ for $v\in[-1,1]^d$. These queries are allowed for every $s$ and $|u^\T x|\le1/64$. Truncate the response difference as a polynomial $p(v)$ at total degree $M=\lceil m/\log64\rceil$. The omitted terms are bounded by $2\sum_{j>M}64^{-j}<2\eps$, so $\nm p_\infty\le4\eps$ on the real cube.

Each monomial coefficient of $p$ has absolute value at most
\[
                2^d(M+1)^d 3^M\nm p_\infty\le\eps^{1/2}
\]
for sufficiently small $\eps$, because $\log3/\log64<1/2$. To see the coefficient bound, expand in products of Chebyshev polynomials $T_j(\cos t)=\cos(jt)$. The cosine orthogonality formula bounds each product coefficient by $2^d\nm p_\infty$. Only total degrees at most $M$ occur by triangularity. The recurrence $T_{j+1}=2vT_j-T_{j-1}$ gives sum of absolute monomial coefficients at most $3^j$ by induction, proving the estimate.

For odd $b=|\gamma|\le M$ the coefficient of $v^\gamma$ in $p$ equals the moment difference times
\[
       [z^b]f(z)\,(64d)^{-b}\binom{b}{\gamma}.
\]
The notation $[z^b]f(z)$ denotes the coefficient alone. Its modulus is at least $h3^{-b/2}$, including at degree one. Choose $c_0<1/\log64$ so that $c_0\log(64d\sqrt3)<1/6$. Then $\eps^{1/2}h^{-1}(64d\sqrt3)^{c_0m}\le\eps^{1/3}$ for small enough $\eps$, as required.
\end{proof}

\begin{lemma}[Packing at prescribed length]\label{l:pack}
For each sufficiently small $\eps$ and each integer $t\ge1$, there are at least $\exp(c_2 mK)$ empirical laws of length $t$ on $X$ whose responses \eqref{eq:ridge} are pairwise separated by more than $2\eps$ in supremum norm. Here $c_2>0$ is independent of $t,\eps$.
\end{lemma}

\begin{proof}
For an integer $n\ge1$ with $N=n^d\le t$, put
\[
     r_j=\frac{n+j}{4dn},\quad 1\le j\le n,\qquad
     x_i(\theta)=(r_{i_1}+\theta_i,r_{i_2},\ldots,r_{i_d}),
          \quad i\in\{1,\ldots,n\}^d .
\]
Here $\theta\in\R^N$ parametrizes the data only. Each grid point receives either $\lfloor t/N\rfloor$ or $\lceil t/N\rceil$ copies, fixed once with total $t$. Its probability $w_i$ is at least $1/(2N)$. For $0\le\theta_i\le1/4$ each row has $\ell_1$ norm at most $3/4$.

Consider the vector $G$ of $N$ odd moments, indexed by $0\le\beta_j<n$,
\[
       G_\beta(\theta)=\sum_i w_i(r_{i_1}+\theta_i)^{2\beta_1+1}
                                      \prod_{j=2}^d r_{i_j}^{2\beta_j}.
\]
The maximal total degree is at most $2dn$. The Jacobian at zero is
\[
       J_0=\diag(2\beta_1+1)\,V^{\otimes d}\,\diag(w_i),
          \qquad V_{a,j}=r_j^{2a},\quad 0\le a<n .
\]
We will use an inverse bound exponential in $n$ rather than in the number $N$ of points.

For $n\ge2$, the $j$th row of $V^{-1}$ is the coefficient vector of the Lagrange polynomial equal to one at $r_j^2$ and zero at the other nodes. Since
$\abs{r_j^2-r_i^2}\ge |j-i|/(8d^2n)$, the absolute row sum is at most
\begin{align*}
  \frac{\prod_{i\ne j}(1+r_i^2)}
       {\prod_{i\ne j}\abs{r_j^2-r_i^2}}
  &\le \frac{(16d^2 n)^{n-1}}{(j-1)!(n-j)!}\\
  &\le \frac{(32d^2 n)^{n-1}}{(n-1)!}\le (64 e d^2)^{n-1}.
\end{align*}
The same final bound holds for $n=1$. Maximum row sums multiply for tensor products. Including the weights gives, for some $C_1>0$ depending only on $d$,
\begin{equation}\label{eq:inverse}
            \nm{J_0^{-1}}_{\infty\to\infty}
           \le 2N(64 e d^2)^{d(n-1)}\le e^{C_1 n}.
\end{equation}

Choose $C_2\ge C_1$ large enough that $a_n=e^{-C_2 n}\le1/4$ and $4n^2a_n\le e^{-C_1 n}/2$ for every $n\ge1$. Throughout $[0,a_n]^N$ the derivative satisfies
\[
            \nm{G'(\theta)-J_0}_{\infty\to\infty}\le4n^2 a_n .
\]
Indeed in column $i$ the varying power has second derivative bounded by $4n^2$ before multiplication by $w_i$, and the weights sum to one. Subtract the fixed linear map $J_0$ along the segment joining any two points of the cube. The integral of the remainder, together with \eqref{eq:inverse}, yields
\begin{equation}\label{eq:bilip}
    \nm{G(\theta)-G(\theta')}_\infty
      \ge \tfrac12 e^{-C_1 n}\nm{\theta-\theta'}_\infty .
\end{equation}
This step uses the same reference matrix along the whole segment, avoiding cancellation between different Jacobians.

Take
\[
    n=\min\{\lfloor t^{1/d}\rfloor,\lfloor c m\rfloor\},\qquad
                 2dc\le c_0,\quad C_2 c\le1/16 ,
\]
with fixed $c>0$. For all small $\eps$, $N=\Theta(K)$ and $a_n\ge\eps^{1/16}$. Choose the parameters independently on a grid of spacing $\eps^{1/4}$ in $[0,a_n]$. Each coordinate has $\exp(\Omega(m))$ choices. Distinct vectors differ in some odd moment by at least $\frac12\eps^{5/16}>\eps^{1/3}$ for small $\eps$, by \eqref{eq:bilip}. Lemma~\ref{l:odd} gives the claimed response separation.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{t:bits}]
No message can answer all queries of \eqref{eq:ridge} within $\eps$ for two different members of the packing. For a randomized scheme, draw a uniform packing member and fix a complete random tape with simultaneous success on at least two thirds of the members, by averaging. Counting the available bit strings proves the lower bound.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{t:nodes}]
Suppose every empirical input admitted a successful probability rule with at most $M$ atoms in $X$. We can assume $M\le K$, or the conclusion already holds. Restrict attention to $u=v/(64d)$ as in Lemma~\ref{l:odd}. The proof of Lemma~\ref{l:pack} uses only these queries. For such $u$ the functions $f(u^\T x)$ are bounded by two and are $2$-Lipschitz in $\ell_\infty$ on $X$. Round each atom toward zero on a mesh of size at most $\eps/8$, costing $O_d(Mm)$ bits. Round weights down to multiples of $1/q$ with $q=\lceil 16M/\eps\rceil$ and put the missing mass on the first atom. The total $\ell_1$ weight change is at most $2M/q$, and the additional cost is $O(M\log(2M/\eps))=O_d(Mm)$ bits. Padding by zero weights is harmless. The quantized rule incurs at most $\eps$ additional error. Applying Lemma~\ref{l:pack} at tolerance $2\eps$ gives $O_d(Mm)\ge\Omega(mK)$. The argument allows the original rule to use arbitrary real weights and observations, without a bound on the cost of finding them.
\end{proof}

\smallhead{Interpretation.}
The dimension of a degree-$k$ moment space explains the support upper bound. Dimension alone would be insufficient for the converse. The approximation target concerns responses to real, bounded ridge queries. The inverse estimate in \eqref{eq:inverse} and the slack between exponents $5/16$ and $1/3$ leave room for exponentially many choices per independently displaced point after both approximation steps.

\subsection{An exponential support cost from a single derivative}
The fixed-time law hides a substantial dependence on the time budget. A scalar derivative gives a direct test at ordinary fixed additive accuracy.

\begin{proposition}\label{prop:depth}
For an integer $L\ge 10$ with $L\le T$ put $N=2^{L-10}$.
Already for $d=1$, $t\ge N$ and $0<\eps\le1/4$, simultaneous
first-derivative accuracy requires $\Omega(N)$ bits in the worst
case. Some inputs require at least $N/2$ support points in any
positive replacement achieving this accuracy. The bounds apply
to every $R$ in \eqref{eq:metric}.
\end{proposition}
\begin{proof}
Use $L$ unit steps of $f(u)=u+\tanh u$ with input $x-b$
and scalar readout. Differentiating the initial additive bias
gives $K_L(x-b)$ where $K_L=(f^{\circ L})'$.
This kernel is even, has $K_L(0)=2^L$ and decreases on the
positive half-line since each factor $f'(f^{\circ j}(u))$ does.
Uniformly in $L$,
\[
 K_L(u)\le 6\max(1,1/|u|)\qquad(u\ne0).
\]
Indeed for $0<u<1$ telescope $f'(v)\le f(v)/v$ by concavity
up to the first iterate reaching one, or the last step if
earlier. The final iterate of this segment is at most two,
so the product is at most $2/u$. From magnitude one onwards
each step adds at least $\tanh 1>3/4$ in magnitude.
The remaining product is at most
$\exp(4e^{-2}/(1-e^{-3/2}))<3$ by
$\operatorname{sech}^2 v\le4e^{-2v}$ for $v\ge0$.
This also handles $u\ge1$ directly.

Put $2N$ locations in $[-1/2,1/2]$ at spacing $D=1/(2N)$.
Choose one endpoint of each consecutive pair. Repeat every
chosen point $\lfloor t/N\rfloor$ times, giving common mass
$m\in[1/(2N),1/N]$, and put leftover rows at one.
For each pair compare two derivative queries, one centered at
each endpoint. Subtract the read at the unchosen endpoint from
that at the chosen one. Our own pair contributes
$m(2^L-K_L(D))$. The other selected points contribute in
absolute sum at most $2mK_L(D)$. Indeed, on each side of the
pair the intervals of distances to its endpoints have length
$D$, disjoint interiors, and left endpoints at least $D$.
Their drops telescope by monotonicity. The leftover mass
contributes at most $K_L(1/2)\le12$ in absolute value.
Since $K_L(D)\le12N$, the difference is at least
\[
       m(2^L-36N)-12\ge482 .
\]
The sign of each ordered difference thus recovers one bit,
even with answer errors $\eps$. This distinguishes $2^N$
histories. Fixing a random tape successful simultaneously on
at least two thirds of the packing gives the randomized claim.

Enlarge each closed pair interval by $D/3$ on both sides.
These intervals remain disjoint. If a replacement has fewer
than $N/2$ atoms, more than $N/2$ intervals are empty.
At each corresponding pair its absolute derivative difference
must exceed $481$. But for any replacement atom, the sum of
absolute kernel differences over the empty pairs is at most
$2K_L(D/3)\le72N$. Indeed on each side of the atom the
distance intervals are disjoint and start at least $D/3$
away. Integrating this bound against the positive replacement
contradicts $481N/2>72N$.
\end{proof}

The peak grows with the derivative being tested. This proof uses absolute accuracy and makes no value-only assertion. The companion \emph{When depth changes the cost of data} \cite{duration} treats a different amplifier for value queries with score feedback. Neither calculation makes the fixed-budget constants here sharp in all regimes.

\section{A numerical diagnostic with the information held fixed}\label{s:num}

We tested two questions separately. Can replacing the signed integration rule by a positive one prevent catastrophic errors on the same message? If moment reconstruction is accurate, does that alone guarantee small errors for realistic finite grids? All designs were previously used to stress the companion method \cite{comp}. This is a targeted replay. It is neither a blind comparison nor a test of the asymptotic constants. The protocol was fixed before the new runs.

\subsection{A practical rule for these examples}

The cases below admit a univariate construction. Given exact probability moments through degree $k$ on $[0,1]$, at $k=0$ use the left endpoint. At $k=2m_0-1$ use $m_0$-node Gaussian quadrature. At $k=2m_0$ apply Gaussian quadrature with $m_0$ nodes to $u\,\ud\lambda(u)$, divide each resulting weight by its positive node and place the remaining mass at zero. This is left Gauss--Radau quadrature. Here $m_0$ is the number of Gaussian nodes requested, unrelated to the logarithm in the theorems.

For clarity, let $p_i$ be the monic orthogonal polynomials of the measure used in the Gaussian step, starting at $p_0=1$. Compute
\[
 H_i=\int p_i^2,\quad \alpha_i=\frac{\int u p_i^2}{H_i},\quad
 \beta_i=H_i/H_{i-1},\quad
 p_{i+1}=(u-\alpha_i)p_i-\beta_i p_{i-1}
\]
with $\beta_0 p_{-1}=0$. Stop at a zero norm. The symmetric tridiagonal matrix has diagonal $\alpha_i$ and subdiagonal $\sqrt{\beta_i}$ for $i\ge1$. The nodes are its eigenvalues and the weights are the total mass times the squared first components of its orthonormal eigenvectors \cite{gw}. A zero measure needs no nodes.

The construction uses only the supplied moments. Indeed the matrix represents compressed multiplication by $u$ on the span of the first $m_0$ orthonormal polynomials, with eigenvalues in $[0,1]$. The three-term recurrence follows since multiplication is symmetric and raises degree by one. Powers through $m_0-1$ applied to the constant are represented exactly. Splitting a moment into an inner product of two such powers, with one additional multiplication if necessary, proves exactness through $2m_0-1$. At early termination the space is invariant modulo zero-norm polynomials. For the even rule, $f(u)-f(0)=u q(u)$ proves exactness through $2m_0$. The endpoint mass is nonnegative by testing the square of the polynomial that is one at zero and vanishes at the Gaussian nodes. The modified measure has no atom at zero, so its multiplication form is strictly positive on the nonzero polynomial space used.

We used exact rational recurrence coefficients and a binary64 eigendecomposition on CPU. The implementation clips nodes to the interval and removes nonpositive weights only within a $10^{-10}$ tolerance, then renormalizes. A greater violation aborts. The largest actual endpoint or sign correction was $2.23\cdot10^{-16}$ or less. We converted the final floating-point nodes and weights to exact rationals, normalized the weights exactly for this audit and compared \emph{all} the scaled moments with the input table. The largest residual was below $5.89\cdot10^{-16}$ in dimension one and $1.32\cdot10^{-16}$ in dimension four. The subsequent model computations used binary64, shifted softmax and explicit forward or reverse differentiation. The moment audit does not enclose arithmetic errors in those computations.

\subsection{Scalar attention on 128 observations}

The sample consists of $(2i+1)/256$, $0\le i<128$. Use $H=1,2,4,8,16,32,64$ equal cells on $[0,1)$ and exact powers about their left endpoints through $k=0,1,2,4,8,12$. In parameter order $(A,b,a,B,C,D,P,b^{\rm step})$, use the two tied scalar networks
\begin{align*}
  & (1/2,-1/4,1,-1/2,1/2,1,3/4,1/8),\\
  & (2,2,1,2,-2,1,-2,0).
\end{align*}
There are $L=1,4,16$ equal steps with total time two. At each cell the positive rule uses $u=H(x-c)$. The signed decoder in \cite{comp} propagates truncated Taylor arrays through each step, integrating the source array against these same moments. Its bias derivative used a complex step. We recomputed all signed outcomes and the full reference locally, then checked the joined records against the earlier tables. A failure is a stopped calculation or absolute error above $.01$ in either the scalar output or the derivative in $b$.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
 & &\multicolumn{3}{c}{All 42 settings}&\multicolumn{3}{c}{Below 356 bits, 17 settings}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
Reader & $L$ & Signed & Positive & Quantile & Signed & Positive & Quantile\\
\midrule
First & 1  & 7 & 6 & 1 & 7 & 6 & 1\\
      & 4  & 6 & 5 & 0 & 6 & 5 & 0\\
      &16  & 6 & 5 & 0 & 6 & 5 & 0\\
Second& 1  &25 &16 & 9 &17 &15 & 9\\
      & 4  &35 &22 &13 &17 &17 &13\\
      &16  &42 &21 &14 &17 &16 &14\\
\midrule
Total & &121&75&37&70&64&37\\
\bottomrule
\end{tabular}
\caption{Failures in the scalar replay. The right block excludes settings in which an exact enumerative histogram fits. Quantiles use a different message with the same bit budget. Both moment methods receive identical information.}\label{tab:one}
\end{table}

\smallhead{Budget control.}
For the declared alphabet $\{0,\ldots,255\}/256$, charge eight count bits and fixed-width integer powers per cell. With $\ell(z)=\lceil\log_2(z+1)\rceil$, the budget is
\[
       b_{\rm tot}=8+H\sum_{j=0}^k\ell\!\left(128(256/H-1)^j\right).
\]
Each possible cell has a slot. Cell count and degree choices $H,k$ are public. An offline control stores $M=\min(128,\lfloor(b_{\rm tot}-8)/8\rfloor)$ midpoint order statistics, at zero-based indices $\lfloor(i+1/2)128/M\rfloor$ for $0\le i<M$, with equal weights. An exact histogram needs only $8+\lceil\log_2\binom{383}{255}\rceil=356$ bits by enumeration of all multisets of this length. These are retained information comparisons. We do not charge offline workspace or give a merge algorithm for the quantile control.

The positive computation finished every time. The signed one encountered 37 nonpositive normalizers. Those 37 cases count among its 121 failures. The 37 failures of the quantile control concern approximation error alone. Table~\ref{tab:one} shows that positive reconstruction corrected 46 failures while introducing none at this threshold. Only six of these corrections occurred below the exact histogram budget. The evenly spaced sample favors quantiles, which had fewer failures and passed every case the positive rule passed. This experiment supplies no compression advantage over that control.

For the second reader, $L=16,H=1,k=12$, the signed absolute errors were about $2.49\cdot10^7$ and $1.69\cdot10^{11}$. The positive rule gave $.00667$ and $.02243$ on seven atoms, still failing the derivative test. The table cost 724 bits. At $H=64,k=12$ the positive rule attained both errors below $10^{-14}$, but used 128 atoms and a 14,216-bit message. That result is essentially exact retention.

\smallhead{A positive approximate denominator can still be unsafe.}
A separate one-step family in \cite{comp} takes $H=1,k=1$, $P=-(1-\delta)/2$ and parameters $(2,2,1,0,\delta,1,P,-1-2\delta)$. The signed functional is $Qf=f(0)+f'(0)/2$. For query state $z=b+2x$, applying $Q$ to the source variable gives the normalizer $e^{Pzb}(1+Pz)$ and context $b+1/(1+Pz)$. Thus the normalizer at $x=0,b=2$ is positive for $\delta>0$. Differentiating the last application of $Q$ gives
\[
        \widehat J=2+1/\delta,\qquad
        \partial_b\widehat J=1+2(\delta-P/\delta)+4P^2/\delta^2 .
\]
The positive reconstruction is the point mass at $1/2$, giving $J=3+2\tanh(\delta-1)$ and $\partial_bJ=1+2\delta(1-\tanh^2(\delta-1))$ at $b=2$. With $\delta=2^{-16}$ its errors against the original sample were below $5.56\cdot10^{-6}$ and $1.44\cdot10^{-6}$. At $\delta=1/2$ they were $.178$ and $.142$. Boundedness alone does not imply high accuracy.

\subsection{Matching the moments while missing the gradient}

In dimension four take $r=s=1$, $B_*=T=2$ and the paired inputs of \cite{comp}. For each $\sigma=\pm1$ and $u,v\in\{-1,1\}$ use $\binom{k}{j}$ copies of
\begin{equation}\label{eq:pair}
  \left(u/4,v/4,(2j-k)/g,8\sigma uv(-1)^j/g\right),
          \qquad 0\le j\le k .
\end{equation}
Choose $k=4,6,12$, $g=64,1024$ and coarse step $16/g$. Both signs give $4\cdot2^k$ observations. The first two coordinates form the anchor. All moments through total degree $k$ coincide in each cell. An odd power of the last coordinate leaves a polynomial of degree less than $k$ in $j$ multiplied by $(-1)^j$, and the alternating binomial sum vanishes. Even powers remove the sign. The two supports are disjoint.

\smallhead{Positive decoding from the shared table.}
The supplied moments imply that the fourth coordinate has mean zero and square $64/g^2$ almost surely, since its squared value has variance zero. The two-point marginal is therefore known. All available mixed moments factor as products of marginals by the same binomial argument. We checked these identities in exact integers. In each cell apply the univariate rule to $(g x_3+15)/30$ and take its product with that fourth marginal. All resulting points are in the cell and the unit $\ell_1$ ball. The rule uses only the moment table and public scale. The unobserved correlation in \eqref{eq:pair} need not vanish. At $k=12$ this construction used 56 atoms, compared with 52 distinct points in either original law.

\smallhead{Two groups of later model choices.}
Run 16 or 128 equal steps. The first panel contains the twelve fixed readers in \cite{comp}, including nine seeded readers at widths one, three and eight. The three other scalar readers use $A=(1/2,1/2,1/2,1/2)$ and $b=1/8$. Their $(a,B,C,D,P,b^{\rm step})$ are
\[
 (1,2,3/4,1,3/4,-1/4),\quad
 (7/4,-1/2,2,5/4,2,1/4),\quad
 (1,2,0,1,3/4,-1/4).
\]
The seeded models use NumPy's default generator with seed 72191, Gaussian matrix entries normalized by row absolute sums for $A,B,C,D$, total absolute sum for $P,a$, all to norm $1.875$, and uniform biases on $[-1/4,1/4]$. For each width two models repeat one block and a third switches blocks halfway. The exact generation order is in the accompanying code.

A separate scalar witness, previously selected in a search for a large gap, uses the following parameters in units of $10^{-6}$,
\begin{align*}
 A&=(-641125,-46386,717697,550262),\\
 (b,a)&=(-1126713,1958399),\\
 (B,C,D,P,b^{\rm step})&=(1958399,1767013,-1767013,-1958399,-1309673).
\end{align*}
The witness repeats the same block. The differential errors below use the full dual of $\nm{\cdot}_*$ with independent perturbations at all steps. This sums the dual block norms. For a row-sum block the dual sums the largest absolute entry in each row, and for the score matrix it takes the largest absolute entry. We also evaluated the restriction to a common dynamic perturbation by summing the dynamic gradients over time before applying the block norms.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
& &\multicolumn{2}{c}{Twelve-reader panel}&\multicolumn{2}{c}{Separate witness}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
$g$ & $k$ & Value & Differential & Value & Differential\\
\midrule
64 &4 &$ .03341$ & $41.84$ & $.1991$ & $1.786$\\
   &6 &$ .02709$ & $31.28$ & $.1136$ & $.9435$\\
   &12&$ .03013$ & $13.35$ & $.1567$ & $2.544$\\
1024 &4 &$2.817\cdot10^{-6}$ & $4.096\cdot10^{-4}$ & $.04609$ & $2.757$\\
     &6 &$1.060\cdot10^{-7}$ & $2.187\cdot10^{-5}$ & $.04600$ & $2.911$\\
     &12&$1.112\cdot10^{-10}$ & $7.721\cdot10^{-8}$ & $.02148$ & $1.474$\\
\bottomrule
\end{tabular}
\caption{Maximum absolute errors of the positive reconstruction over both input signs, both depths and the indicated readers. The maxima in different columns can come from different runs. The greater $g$ changes the data as well as the anchoring grid.}\label{tab:pair}
\end{table}

Table~\ref{tab:pair} shows a large discrepancy even with a moment residual near machine precision. At $g=1024,k=12$, every tested differential error on the original panel was below $8\cdot10^{-8}$. The extra witness yielded an error above one. Across the 312 cases, 48 had value or full differential error above $.01$, including all 24 witness cases. At $g=64,k=4$ even the common-perturbation differential error on the first panel reached $41.7$.

The distinction between a bad rule and insufficient information can be seen at $g=1024,k=12,L=16$. The witness produced a value difference $.00528417$ and an initial-bias derivative difference $.02621558$ between the two original laws. These two differences were independently enclosed by integer interval arithmetic in \cite{comp}. Since the messages coincide, any deterministic decoder must incur at least half of each difference on some sign, possibly different signs for the two criteria. The actual positive rule gave value errors $.001706$ and $.003578$, and bias derivative errors $.04305$ and $.01683$. Some loss is forced by the information. This particular choice of positive rule need not minimize that loss.

\subsection{Training on the reconstruction}\label{sec:training}
We optimize three parameters in an interacting scalar model, keeping the score scale $P$ fixed. Use the same 128 inputs and one unit step with $A=D=a=1$ and zero initial bias. With $\theta=(B,C,b)$, minimize
\[
 \int\tanh(Bx+C H(x)+b)\,\ud\lambda(x)+\|\theta\|_2^2/8,
 \qquad H(x)=\frac{\int y e^{Pxy}\,\ud\lambda(y)}{\int e^{Pxy}\,\ud\lambda(y)} .
\]
The omitted residual mean is constant in $\theta$. Use 500 projected gradient steps of size $.05$ in $[-2,2]^3$ from $(.4,-.3,.2)$. The full-data trajectory defines the reference. Every compressed trajectory is also evaluated on the full data.

For $K=2,3,4$ take moments through degree $2K-1$. Positive reconstruction uses Gaussian quadrature by a generalized symmetric eigenproblem. The comparison truncates the numerator and denominator separately in $x,y$ at that degree about zero, divides as formal series in $x$, composes $\tanh$ and integrates by the same moments. Its gradient uses $1-\tanh^2$ in the same algebra. This implementation is independent of the multistep comparison above. Each quadrature moment residual is below $10^{-11}$. Across two gradient test points per run, the largest coordinate discrepancy against central differences with step $10^{-6}$ was below $7\cdot10^{-11}$. Controls use $K$ equally weighted midpoints $(j+1/2)/K$ or $K$ distinct uniformly sampled observations. This matches support for the positive controls. It places no common bit constraint on them.

\begin{table}[ht]\centering\small
\caption{Largest distance from full-data parameters during 500 updates. Subsets average the per-run maxima over 32 draws.}\label{tab:traj}
\begin{tabular}{@{}rrr rrr@{}}
\toprule
$P$&$K$&Positive&Signed&Midpoints&Subsets\\
\midrule
$.75$&2&$1.64\cdot10^{-4}$&.00453&.01462&.22037\\
&3&$1.13\cdot10^{-6}$&.00072&.00645&.15601\\
&4&$6.64\cdot10^{-10}$&.000019&.00361&.14957\\
$4$&2&.00770&1.04539&.03204&.23198\\
&3&.000235&.22652&.01427&.16875\\
&4&$4.19\cdot10^{-6}$&.05636&.00803&.16159\\
$-4$&2&.01036&1.35998&.03781&.24321\\
&3&.000319&.24881&.01723&.15818\\
&4&$5.95\cdot10^{-6}$&.05206&.00978&.14886\\
\bottomrule
\end{tabular}
\end{table}
Quadrature was closest in all nine cells of Table~\ref{tab:traj}. All signed runs remained finite. The single-cell denominator has constant coefficient one and formal division is always possible here. At $P=4,K=3$ the final full-data loss minus the reference loss was $-3.29\cdot10^{-8}$ for quadrature, $2.52\cdot10^{-5}$ for midpoints and $.00645$ for the signed rule. The difference can be negative since 500 steps need not reach the exact minimum. These examples train a scalar update with accurate input moments and a fixed attention kernel. They do not certify the sufficient grid resolution or a saving on large-model training.

\begin{figure}[ht]\centering\begin{tikzpicture}[x=1pt,y=1pt,font=\scriptsize]
\draw[black,dotted,thick] (16,152)--(31,152);\node[anchor=west] at (32,152) {Full};
\draw[blue!75!black,dashed,thick] (97,152)--(112,152);\node[anchor=west] at (113,152) {Subset};
\draw[clay,solid,thick] (178,152)--(193,152);\node[anchor=west] at (194,152) {Signed};
\draw[violet,densely dashed,thick] (259,152)--(274,152);\node[anchor=west] at (275,152) {Midpoints};
\draw[pine,solid,thick] (340,152)--(355,152);\node[anchor=west] at (356,152) {Positive};
\node[font=\footnotesize\bfseries] at (114,132) {Parameter distance};
\draw[black!12] (32,20.0)--(196,20.0);\node[anchor=east] at (32,20.0) {$10^{-5}$};
\draw[black!12] (32,40.0)--(196,40.0);\node[anchor=east] at (32,40.0) {$10^{-4}$};
\draw[black!12] (32,60.0)--(196,60.0);\node[anchor=east] at (32,60.0) {$10^{-3}$};
\draw[black!12] (32,80.0)--(196,80.0);\node[anchor=east] at (32,80.0) {$10^{-2}$};
\draw[black!12] (32,100.0)--(196,100.0);\node[anchor=east] at (32,100.0) {$10^{-1}$};
\draw[black!12] (32,120.0)--(196,120.0);\node[anchor=east] at (32,120.0) {$10^{0}$};
\node at (32.00,11) {0};
\node at (60.98,11) {2};
\node at (95.26,11) {10};
\node at (135.73,11) {50};
\node at (171.91,11) {200};
\node at (196.00,11) {500};
\node at (114,0) {Update};
\draw[blue!75!black,dashed,line width=.93pt] plot coordinates {(50.29,79.61) (60.98,85.78) (68.57,89.38) (74.46,91.86) (79.27,93.70) (83.33,95.10) (86.86,96.20) (89.96,97.07) (92.74,97.77) (95.26,98.35) (97.55,98.83) (99.67,99.25) (101.62,99.61) (103.44,99.93) (105.14,100.22) (106.74,100.48) (108.25,100.72) (109.68,100.94) (111.03,101.14) (112.32,101.32) (117.95,102.09) (122.59,102.64) (126.54,103.05) (129.97,103.36) (133.00,103.59) (135.73,103.77) (138.19,103.91) (140.45,104.01) (142.53,104.09) (144.45,104.16) (146.25,104.20) (147.93,104.24) (149.51,104.26) (151.00,104.28) (152.41,104.29) (153.75,104.30) (156.24,104.31) (158.52,104.31) (160.61,104.30) (162.55,104.29) (164.36,104.28) (166.05,104.27) (167.64,104.26) (169.14,104.25) (170.56,104.24) (171.91,104.23) (173.19,104.23) (174.41,104.22) (175.58,104.22) (176.69,104.21) (177.77,104.21) (178.80,104.20) (179.79,104.20) (180.75,104.20) (181.67,104.19) (182.56,104.19) (183.42,104.19) (184.26,104.19) (185.07,104.19) (185.85,104.19) (186.61,104.18) (187.35,104.18) (188.08,104.18) (188.78,104.18) (189.46,104.18) (190.13,104.18) (190.78,104.18) (191.41,104.18) (192.03,104.18) (192.63,104.18) (193.23,104.18) (193.80,104.18) (194.37,104.18) (194.93,104.18) (195.47,104.18) (196.00,104.18)};
\draw[clay,solid,line width=.93pt] plot coordinates {(50.29,80.20) (60.98,86.13) (68.57,89.51) (74.46,91.82) (79.27,93.53) (83.33,94.86) (86.86,95.92) (89.96,96.79) (92.74,97.52) (95.26,98.15) (97.55,98.70) (99.67,99.19) (101.62,99.63) (103.44,100.03) (105.14,100.39) (106.74,100.72) (108.25,101.03) (109.68,101.31) (111.03,101.57) (112.32,101.81) (117.95,102.79) (122.59,103.51) (126.54,104.04) (129.97,104.46) (133.00,104.78) (135.73,105.04) (138.19,105.26) (140.45,105.43) (142.53,105.58) (144.45,105.70) (146.25,105.81) (147.93,105.90) (149.51,105.98) (151.00,106.05) (152.41,106.11) (153.75,106.17) (156.24,106.26) (158.52,106.34) (160.61,106.41) (162.55,106.47) (164.36,106.52) (166.05,106.57) (167.64,106.61) (169.14,106.65) (170.56,106.69) (171.91,106.72) (173.19,106.75) (174.41,106.78) (175.58,106.81) (176.69,106.83) (177.77,106.86) (178.80,106.88) (179.79,106.90) (180.75,106.92) (181.67,106.94) (182.56,106.95) (183.42,106.97) (184.26,106.98) (185.07,106.99) (185.85,107.00) (186.61,107.02) (187.35,107.03) (188.08,107.03) (188.78,107.04) (189.46,107.05) (190.13,107.06) (190.78,107.06) (191.41,107.07) (192.03,107.07) (192.63,107.08) (193.23,107.08) (193.80,107.09) (194.37,107.09) (194.93,107.10) (195.47,107.10) (196.00,107.10)};
\draw[violet,densely dashed,line width=.93pt] plot coordinates {(50.29,58.75) (60.98,64.83) (68.57,68.33) (74.46,70.71) (79.27,72.44) (83.33,73.75) (86.86,74.76) (89.96,75.57) (92.74,76.23) (95.26,76.80) (97.55,77.29) (99.67,77.74) (101.62,78.14) (103.44,78.51) (105.14,78.84) (106.74,79.16) (108.25,79.44) (109.68,79.71) (111.03,79.95) (112.32,80.18) (117.95,81.07) (122.59,81.68) (126.54,82.10) (129.97,82.40) (133.00,82.61) (135.73,82.76) (138.19,82.87) (140.45,82.95) (142.53,83.00) (144.45,83.04) (146.25,83.06) (147.93,83.08) (149.51,83.08) (151.00,83.09) (152.41,83.09) (153.75,83.08) (156.24,83.07) (158.52,83.05) (160.61,83.04) (162.55,83.02) (164.36,83.01) (166.05,83.00) (167.64,82.99) (169.14,82.98) (170.56,82.97) (171.91,82.96) (173.19,82.96) (174.41,82.95) (175.58,82.94) (176.69,82.94) (177.77,82.94) (178.80,82.93) (179.79,82.93) (180.75,82.93) (181.67,82.92) (182.56,82.92) (183.42,82.92) (184.26,82.92) (185.07,82.92) (185.85,82.91) (186.61,82.91) (187.35,82.91) (188.08,82.91) (188.78,82.91) (189.46,82.91) (190.13,82.91) (190.78,82.91) (191.41,82.91) (192.03,82.91) (192.63,82.91) (193.23,82.90) (193.80,82.90) (194.37,82.90) (194.93,82.90) (195.47,82.90) (196.00,82.90)};
\draw[pine,solid,line width=.93pt] plot coordinates {(50.29,24.28) (60.98,30.37) (68.57,33.83) (74.46,36.16) (79.27,37.82) (83.33,39.05) (86.86,39.99) (89.96,40.72) (92.74,41.33) (95.26,41.86) (97.55,42.32) (99.67,42.74) (101.62,43.13) (103.44,43.49) (105.14,43.82) (106.74,44.13) (108.25,44.41) (109.68,44.67) (111.03,44.91) (112.32,45.13) (117.95,45.98) (122.59,46.53) (126.54,46.89) (129.97,47.12) (133.00,47.27) (135.73,47.36) (138.19,47.40) (140.45,47.42) (142.53,47.41) (144.45,47.38) (146.25,47.34) (147.93,47.30) (149.51,47.25) (151.00,47.19) (152.41,47.13) (153.75,47.07) (156.24,46.94) (158.52,46.82) (160.61,46.70) (162.55,46.59) (164.36,46.48) (166.05,46.38) (167.64,46.29) (169.14,46.21) (170.56,46.13) (171.91,46.07) (173.19,46.00) (174.41,45.95) (175.58,45.89) (176.69,45.85) (177.77,45.80) (178.80,45.77) (179.79,45.73) (180.75,45.70) (181.67,45.67) (182.56,45.65) (183.42,45.63) (184.26,45.61) (185.07,45.59) (185.85,45.57) (186.61,45.56) (187.35,45.54) (188.08,45.53) (188.78,45.52) (189.46,45.51) (190.13,45.51) (190.78,45.50) (191.41,45.49) (192.03,45.49) (192.63,45.48) (193.23,45.48) (193.80,45.47) (194.37,45.47) (194.93,45.46) (195.47,45.46) (196.00,45.46)};
\node[font=\footnotesize\bfseries] at (332,132) {Loss on the full sample};
\draw[black!12] (250,20.0)--(414,20.0);\node[anchor=east] at (250,20.0) {-0.75};
\draw[black!12] (250,45.0)--(414,45.0);\node[anchor=east] at (250,45.0) {-0.5};
\draw[black!12] (250,70.0)--(414,70.0);\node[anchor=east] at (250,70.0) {-0.25};
\draw[black!12] (250,95.0)--(414,95.0);\node[anchor=east] at (250,95.0) {0};
\draw[black!12] (250,120.0)--(414,120.0);\node[anchor=east] at (250,120.0) {0.25};
\node at (250.00,11) {0};
\node at (278.98,11) {2};
\node at (313.26,11) {10};
\node at (353.73,11) {50};
\node at (389.91,11) {200};
\node at (414.00,11) {500};
\node at (332,0) {Update};
\draw[black,dotted,line width=.93pt] plot coordinates {(250.00,118.71) (268.29,110.56) (278.98,102.19) (286.57,93.81) (292.46,85.66) (297.27,77.94) (301.33,70.84) (304.86,64.45) (307.96,58.81) (310.74,53.91) (313.26,49.68) (315.55,46.06) (317.67,42.97) (319.62,40.33) (321.44,38.08) (323.14,36.16) (324.74,34.51) (326.25,33.09) (327.68,31.87) (329.03,30.81) (330.32,29.88) (335.95,26.73) (340.59,25.01) (344.54,24.01) (347.97,23.38) (351.00,22.97) (353.73,22.69) (356.19,22.49) (358.45,22.34) (360.53,22.22) (362.45,22.13) (364.25,22.06) (365.93,22.00) (367.51,21.94) (369.00,21.90) (370.41,21.86) (371.75,21.83) (374.24,21.77) (376.52,21.73) (378.61,21.70) (380.55,21.68) (382.36,21.66) (384.05,21.64) (385.64,21.63) (387.14,21.62) (388.56,21.62) (389.91,21.61) (391.19,21.61) (392.41,21.60) (393.58,21.60) (394.69,21.60) (395.77,21.60) (396.80,21.60) (397.79,21.60) (398.75,21.59) (399.67,21.59) (400.56,21.59) (401.42,21.59) (402.26,21.59) (403.07,21.59) (403.85,21.59) (404.61,21.59) (405.35,21.59) (406.08,21.59) (406.78,21.59) (407.46,21.59) (408.13,21.59) (408.78,21.59) (409.41,21.59) (410.03,21.59) (410.63,21.59) (411.23,21.59) (411.80,21.59) (412.37,21.59) (412.93,21.59) (413.47,21.59) (414.00,21.59)};
\draw[blue!75!black,dashed,line width=.93pt] plot coordinates {(250.00,118.71) (268.29,110.79) (278.98,102.65) (286.57,94.50) (292.46,86.55) (297.27,79.03) (301.33,72.09) (304.86,65.83) (307.96,60.28) (310.74,55.41) (313.26,51.17) (315.55,47.51) (317.67,44.36) (319.62,41.64) (321.44,39.30) (323.14,37.29) (324.74,35.55) (326.25,34.04) (327.68,32.73) (329.03,31.59) (330.32,30.60) (335.95,27.20) (340.59,25.34) (344.54,24.28) (347.97,23.63) (351.00,23.22) (353.73,22.95) (356.19,22.76) (358.45,22.63) (360.53,22.53) (362.45,22.45) (364.25,22.39) (365.93,22.34) (367.51,22.31) (369.00,22.27) (370.41,22.25) (371.75,22.22) (374.24,22.19) (376.52,22.16) (378.61,22.14) (380.55,22.13) (382.36,22.12) (384.05,22.12) (385.64,22.11) (387.14,22.11) (388.56,22.11) (389.91,22.11) (391.19,22.11) (392.41,22.11) (393.58,22.11) (394.69,22.11) (395.77,22.11) (396.80,22.11) (397.79,22.11) (398.75,22.12) (399.67,22.12) (400.56,22.12) (401.42,22.12) (402.26,22.12) (403.07,22.12) (403.85,22.12) (404.61,22.12) (405.35,22.12) (406.08,22.12) (406.78,22.12) (407.46,22.12) (408.13,22.12) (408.78,22.12) (409.41,22.12) (410.03,22.13) (410.63,22.13) (411.23,22.13) (411.80,22.13) (412.37,22.13) (412.93,22.13) (413.47,22.13) (414.00,22.13)};
\draw[clay,solid,line width=.93pt] plot coordinates {(250.00,118.71) (268.29,111.16) (278.98,103.37) (286.57,95.48) (292.46,87.70) (297.27,80.19) (301.33,73.14) (304.86,66.66) (307.96,60.82) (310.74,55.65) (313.26,51.12) (315.55,47.19) (317.67,43.80) (319.62,40.89) (321.44,38.40) (323.14,36.26) (324.74,34.42) (326.25,32.84) (327.68,31.48) (329.03,30.30) (330.32,29.29) (335.95,25.87) (340.59,24.10) (344.54,23.13) (347.97,22.59) (351.00,22.27) (353.73,22.09) (356.19,21.98) (358.45,21.92) (360.53,21.88) (362.45,21.86) (364.25,21.85) (365.93,21.84) (367.51,21.84) (369.00,21.85) (370.41,21.85) (371.75,21.86) (374.24,21.87) (376.52,21.89) (378.61,21.91) (380.55,21.94) (382.36,21.96) (384.05,21.98) (385.64,22.00) (387.14,22.02) (388.56,22.04) (389.91,22.06) (391.19,22.07) (392.41,22.09) (393.58,22.10) (394.69,22.12) (395.77,22.13) (396.80,22.14) (397.79,22.15) (398.75,22.16) (399.67,22.17) (400.56,22.17) (401.42,22.18) (402.26,22.19) (403.07,22.19) (403.85,22.20) (404.61,22.20) (405.35,22.21) (406.08,22.21) (406.78,22.22) (407.46,22.22) (408.13,22.22) (408.78,22.22) (409.41,22.23) (410.03,22.23) (410.63,22.23) (411.23,22.23) (411.80,22.23) (412.37,22.23) (412.93,22.24) (413.47,22.24) (414.00,22.24)};
\draw[violet,densely dashed,line width=.93pt] plot coordinates {(250.00,118.71) (268.29,110.62) (278.98,102.30) (286.57,93.97) (292.46,85.86) (297.27,78.16) (301.33,71.06) (304.86,64.65) (307.96,58.98) (310.74,54.04) (313.26,49.77) (315.55,46.11) (317.67,42.98) (319.62,40.32) (321.44,38.04) (323.14,36.09) (324.74,34.42) (326.25,32.98) (327.68,31.75) (329.03,30.67) (330.32,29.74) (335.95,26.57) (340.59,24.85) (344.54,23.86) (347.97,23.25) (351.00,22.85) (353.73,22.58) (356.19,22.39) (358.45,22.25) (360.53,22.14) (362.45,22.06) (364.25,21.99) (365.93,21.93) (367.51,21.88) (369.00,21.84) (370.41,21.81) (371.75,21.78) (374.24,21.73) (376.52,21.70) (378.61,21.67) (380.55,21.65) (382.36,21.64) (384.05,21.62) (385.64,21.61) (387.14,21.61) (388.56,21.60) (389.91,21.60) (391.19,21.60) (392.41,21.60) (393.58,21.59) (394.69,21.59) (395.77,21.59) (396.80,21.59) (397.79,21.59) (398.75,21.59) (399.67,21.59) (400.56,21.59) (401.42,21.59) (402.26,21.59) (403.07,21.59) (403.85,21.59) (404.61,21.59) (405.35,21.59) (406.08,21.59) (406.78,21.59) (407.46,21.59) (408.13,21.59) (408.78,21.59) (409.41,21.59) (410.03,21.59) (410.63,21.59) (411.23,21.59) (411.80,21.59) (412.37,21.59) (412.93,21.59) (413.47,21.59) (414.00,21.59)};
\draw[pine,solid,line width=.93pt] plot coordinates {(250.00,118.71) (268.29,110.56) (278.98,102.19) (286.57,93.81) (292.46,85.66) (297.27,77.95) (301.33,70.84) (304.86,64.46) (307.96,58.82) (310.74,53.91) (313.26,49.68) (315.55,46.06) (317.67,42.97) (319.62,40.33) (321.44,38.08) (323.14,36.16) (324.74,34.51) (326.25,33.09) (327.68,31.86) (329.03,30.80) (330.32,29.88) (335.95,26.73) (340.59,25.01) (344.54,24.00) (347.97,23.38) (351.00,22.97) (353.73,22.69) (356.19,22.49) (358.45,22.34) (360.53,22.22) (362.45,22.13) (364.25,22.06) (365.93,21.99) (367.51,21.94) (369.00,21.90) (370.41,21.86) (371.75,21.83) (374.24,21.77) (376.52,21.73) (378.61,21.70) (380.55,21.68) (382.36,21.66) (384.05,21.64) (385.64,21.63) (387.14,21.62) (388.56,21.62) (389.91,21.61) (391.19,21.61) (392.41,21.60) (393.58,21.60) (394.69,21.60) (395.77,21.60) (396.80,21.60) (397.79,21.60) (398.75,21.59) (399.67,21.59) (400.56,21.59) (401.42,21.59) (402.26,21.59) (403.07,21.59) (403.85,21.59) (404.61,21.59) (405.35,21.59) (406.08,21.59) (406.78,21.59) (407.46,21.59) (408.13,21.59) (408.78,21.59) (409.41,21.59) (410.03,21.59) (410.63,21.59) (411.23,21.59) (411.80,21.59) (412.37,21.59) (412.93,21.59) (413.47,21.59) (414.00,21.59)};
\end{tikzpicture}\caption{Training at $P=4,K=3$. Distance from the reference starts at update one on a logarithmic scale. Time uses $\log(1+j)$. Subset curves average 32 runs. Similar losses can mask markedly different parameters.}\end{figure}
\section{Conclusions and limits}

At fixed input dimension and bounded residual time, one scalar analytic update already demands the asymptotic storage needed for an interacting family of arbitrary depth and width. The matching positive support bound distinguishes stored bits from the number of weighted observations needed by an ordinary network evaluator. Positivity controls the normalizers and allows a certificate based on the moments of the decoded law, regardless of node conditioning.

Several practical questions remain. The constants in the common analytic neighborhood can make the sufficient cells extremely small. The general linear program can be impractical, and the specialized numerical rules here use exact moment input. Our finite tests did not evaluate the complete rounded encoder at its sufficient scale. They also showed why small moment residuals on convenient grids and good performance on fixed readers can coexist with large derivative errors. A method competitive with strong finite-bit baselines in moderate dimensions would require further work. For arbitrary merges and superpolynomial sample lengths we have not closed the dependence on $\log t$ in \eqref{eq:stream}.

\smallhead{Reproduction.}
The standalone scripts in \emph{deep/ystable} regenerate the signed and positive comparisons. The directory \emph{trajectory} supplies the training program, all parameter iterates and the separate losses. Run \emph{sh reproduce.sh} at the top level of an extracted working copy. We used Python 3.12 and NumPy 2.3 on CPU. No measured speedup, broad compression advantage or population claim follows from these tests.

\end{document}